\documentclass[11pt,letterpaper]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdftitle={Every operator of Fourier type 2 factors through a Hilbert space},pdfauthor={Ian D'Ambrosio}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\eps}{\varepsilon}
\newcommand{\dual}[1]{\widehat{#1}}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bignorm}[1]{\Bigl\lVert #1\Bigr\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\title[Fourier type 2 and Hilbert space factorization]{Every operator of Fourier type 2\\ factors through a Hilbert space}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
An operator between complex Banach spaces has Fourier type~2 if it satisfies the Plancherel inequality for vector-valued functions, up to a constant.
Kwapie\'n proved in 1972 that a Banach space whose identity operator has Fourier type~2 is isomorphic to a Hilbert space.
Whether every operator of Fourier type~2 factors through a Hilbert space was recorded as an open question by Hinrichs in 2001 and by Pietsch in 2007.
We prove that it does.
On every infinite locally compact abelian group the Fourier type~2 norm of an operator equals its Hilbert space factorization norm, with constant one.
The same number is the limit of the Fourier type~2 norms over all finite abelian groups as the order grows.
The proof rests on a universality property of finite Fourier matrices.
Fix a size $d$ and an error.
On every sufficiently large finite abelian group there are $d$ disjoint sets of sites, and $d$ disjoint sets of frequencies, with the following property.
If each coordinate of a vector is copied to its own set, with suitable phases, then one Fourier transform acts as any prescribed $d\times d$ unitary matrix, up to that error.
The sets do not depend on the matrix.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Let $G$ be a locally compact abelian group, always assumed Hausdorff, with dual group $\dual G$.
Fix a Haar measure on $G$ and the dual Haar measure on $\dual G$, so that the Fourier transform
\[
 \dual f(\xi)=\int_G f(t)\,\conj{\xi(t)}\,dt
\]
extends to a unitary operator from $L^2(G)$ onto $L^2(\dual G)$ (Plancherel's theorem, see \cite[Theorem 59]{Tao}).
Let $T:X\to Y$ be a bounded linear operator between complex Banach spaces.
Write $c_G(T)$ for the least $c\in[0,\infty]$ such that
\begin{equation}\label{type}
 \bignorm{\sum_j \dual{f_j}\,Tx_j}_{L^2(\dual G;Y)}\le c\,\bignorm{\sum_j f_j\,x_j}_{L^2(G;X)}
\end{equation}
for all finite sums with $f_j\in L^2(G)$ and $x_j\in X$.
The operator $T$ has \emph{Fourier type $2$ with respect to $G$} if $c_G(T)<\infty$.
The choice of Haar measure does not affect $c_G(T)$.

Write $\gamma_2(T)$ for the infimum of $\norm A\norm B$ over all factorizations $T=BA$ through a complex Hilbert space $H$, with bounded operators $A:X\to H$ and $B:H\to Y$.
Put $\gamma_2(T)=\infty$ if there is no such factorization.
If $T=BA$, then Plancherel's theorem holds for the $H$-valued functions $\sum_j f_jAx_j$, and therefore $c_G(T)\le\gamma_2(T)$.
The question is the converse: \emph{does every operator of Fourier type $2$ factor through a Hilbert space?}

Kwapie\'n \cite{Kw} proved that the identity operator of $X$ has Fourier type $2$ with respect to $\R$ if and only if $X$ is isomorphic to a Hilbert space.
Radyna and Sidorik \cite{RS} state this for every infinite locally compact abelian group.
Hinrichs \cite[p.~199]{Hi} writes: ``It is an open question whether every Fourier type 2 operator factors through a Hilbert space.''
He refers to the books of Defant and Floret \cite{DF} and of Pietsch and Wenzel \cite{PW}.
Piotrowski \cite[p.~44]{Pio} also states the question, says that it was posed, for example, in \cite{PW}, and asks it for an arbitrary locally compact abelian group.
Pietsch \cite[6.3.15.3]{Pi} calls it a long-standing open problem ``whether every operator of Fourier type 2 factors through a Hilbert space'', and he writes that partial results of Hinrichs support the conjecture that the answer is negative.
We show that the answer is positive.

\begin{theorem}\label{factor}
Let $T:X\to Y$ be a bounded linear operator between complex Banach spaces, and let $G$ be an infinite locally compact abelian group.
Then
\[
 c_G(T)=\gamma_2(T)=\lim_{|L|\to\infty}c_L(T),
\]
where the limit is taken through all finite abelian groups $L$.
All three quantities may be infinite.
If $\gamma_2(T)<\infty$, then the infimum that defines $\gamma_2(T)$ is attained.
\end{theorem}

In particular every operator of Fourier type $2$ with respect to one infinite group factors through a Hilbert space, and the Fourier type $2$ norm is the same for all infinite groups.
No separability or countability of $G$, $X$ or $Y$ is needed.
The group has to be infinite: for a finite group $L$, the Cauchy--Schwarz inequality gives $c_L(T)\le|L|^{1/2}\norm T$ for every bounded operator $T$, whether it factors or not.

For the identity operator of $X$, Theorem \ref{factor} gives a form of Kwapie\'n's theorem with the exact constant.
If $\mathrm{Id}_X=BA$, then $A$ is an isomorphism onto the closed subspace $A(X)$ of $H$, and $\norm A\norm{A^{-1}}\le\norm A\norm B$.
Thus $c_G(\mathrm{Id}_X)$ is the least Banach--Mazur distance from $X$ to a Hilbert space, and it is infinite if $X$ is not isomorphic to one.

\subsection{One Fourier matrix contains every unitary matrix}
For a finite abelian group $G$ let
\[
 F_G=\bigl(|G|^{-1/2}\,\conj{\xi(x)}\bigr)_{\xi\in\dual G,\ x\in G}
\]
be its unitary Fourier matrix.
All matrix norms below are operator norms between Euclidean spaces.

\begin{definition}
Let $\Omega$ be a finite set.
A \emph{copy} is a linear map $J:\C^d\to\C^\Omega$ of the form
\[
 (Jv)(x)=m^{-1/2}\,\omega(x)\,v_j\quad(x\in E_j),\qquad (Jv)(x)=0\quad\text{for all other }x,
\]
where $E_1,\dots,E_d\subset\Omega$ are disjoint sets of the same size $m>0$ and $\abs{\omega(x)}=1$.
We call $(E_1,\dots,E_d)$ the \emph{labelled sets} of $J$, the $\omega(x)$ its \emph{phases}, and $dm/|\Omega|$ its \emph{coverage}.
\end{definition}

\begin{theorem}\label{main}
For every integer $d\ge1$ and every $\eps>0$ there is a number $N_0$ with the following property.
Let $G$ be a finite abelian group with $|G|\ge N_0$.
There are $d$ disjoint sets of equal size in $G$, and $d$ disjoint sets of equal size in $\dual G$, each family covering at least the fraction $1-\eps$ of its group, such that for every unitary $d\times d$ matrix $U$ there are copies $J:\C^d\to\C^G$ and $K:\C^d\to\C^{\dual G}$ with these labelled sets and
\[
 \norm{F_GJ-KU}<\eps .
\]
\end{theorem}

Only the phases of $J$ and $K$ depend on $U$.
The sets have to be large.
For $G=\Z/2\Z$ and $d=2$ each set is one point, phases do not change the moduli of matrix entries, and all entries of $F_G$ have modulus $1/\sqrt2$.
So the identity matrix is not reached there.

Decompositions of a matrix into many Fourier matrices and diagonal matrices are known.
Schmid, Steinwandt, M\"uller-Quade, R\"otteler and Beth \cite{SSMRB} proved that every complex square matrix is a product of circulant and diagonal matrices (we refer to the published abstract), and the Fourier matrix of a cyclic group diagonalizes the circulant matrices.
L\'opez Pastor, Lundeen and Marquardt \cite{LLM} proved that for even $N$ every unitary $N\times N$ matrix is a product of $6N$ Fourier matrices of $\Z/N\Z$ and $6N+1$ diagonal unitary matrices.
These products contain several Fourier matrices in general, and each has the size of the given matrix.
Theorem \ref{main} is different.
It uses one Fourier matrix, of a larger group, with phases on its two sides, and the sets are fixed before the matrix $U$ is given.
Its proof uses a density statement of the known kind, for the Fourier matrix of an elementary abelian group and diagonal unitary matrices.
Section \ref{elementary} contains a proof of it.

\subsection{Why the matrix theorem gives the operator theorem}
For a Banach space $X$ let $\ell^2_d(X)$ be the space $X^d$ with the norm $(\sum_j\norm{x_j}^2)^{1/2}$, and define $\ell^2(\Omega;X)$ in the same way for a finite set $\Omega$.
Hilbert space factorization can be tested on unitary matrices: $\gamma_2(T)$ is the least $C$ such that
\begin{equation}\label{unitarytest}
 \sum_i\bignorm{\sum_jU_{ij}Tx_j}^2\le C^2\sum_j\norm{x_j}^2
\end{equation}
for all unitary matrices $U$ of all sizes.
This criterion is classical.
Hinrichs \cite[Theorem 1.2]{Hi} states it for matrices of norm at most one and with an unspecified constant.
He refers to \cite{PW} for a proof and attributes it mainly to Kwapie\'n.
Every square matrix of norm at most one is a convex combination of unitary matrices, so it is enough to test unitary matrices.
Proposition \ref{test} contains a proof with the exact constant.
The inequality \eqref{type} for a finite group is the single test $U=F_G$.

A copy is an isometry from $\ell^2_d(X)$ into $\ell^2(\Omega;X)$ for \emph{every} Banach space $X$, because its sets are disjoint and have equal size.
For the same reason its adjoint is a contraction.
By Theorem \ref{main}, the matrix $K^*F_GJ$ is close to $U$, and so the single test on a large group controls the test for $U$.
In this way, for a fixed size $d$ and up to a small error, one Fourier matrix performs all unitary tests of size $d$.

This does not contradict the negative results.
Hinrichs \cite[Theorem 1.3]{Hi} proved that for every choice of $n\times n$ matrices $A_n$ of norm at most one there are operators $T_n$ with the following property.
The least constant that works in \eqref{unitarytest} for all $n\times n$ matrices of norm at most one is $1$, but the least constant for $A_n$ alone is $o(n^{-\alpha})$ for every $\alpha<1/10$.
There the two sizes are equal and the operator changes with $n$.
Here the size $|G|$ is much larger than $d$, and Theorem \ref{main} gives no bound for $N_0$.

\subsection{The idea of the proof of Theorem \ref{main}}
Suppose that $F_GJ_U\approx K_UU$ and $F_GJ_V\approx K_VV$, and that the labelled sets are the same for $U$ and for $V$.
Then a diagonal unitary matrix $\Lambda$ on $\C^{\dual G}$ can turn the phases of $K_U$ into those of $K_V$.
It follows that the multiplier $F_G^*\Lambda F_G$ carries $J_U$ approximately to $J_VV^*U$ (Lemma \ref{join}).
If all these multipliers sit inside one larger Fourier matrix, with common labelled sets, then the passage from $U,V$ to $V^*U$ can be repeated.
The key step is therefore the following identity, which puts multipliers inside a Fourier matrix.
On $\Fq\times\Fq$ consider the function $\chi(y)\psi((s+a)x/y)$, where $\psi$ is an additive and $\chi$ a multiplicative character.
Its Fourier transform in the variable $x$ lives on the curve $\xi y=s+a$.
There $\chi(y)=\chi(s+a)\conj{\chi(\xi)}$, and the phase $\conj{\chi(\xi)}$ does not depend on $a$.
So the character $\chi$ multiplies the $a$-th coordinate by the number $\chi(s+a)$ (Lemma \ref{multiplier}).
If $s$ has high degree over the field of the labels $a$, then the numbers $\chi(s+a)$ can be prescribed almost arbitrarily (Lemma \ref{moment}).
These steps give Theorem \ref{main} for some elementary abelian group (Section \ref{elementary}).
Section \ref{transfer} carries Fourier matrices of elementary groups to every large finite abelian group.
An elementary $2$-group serves all groups of large exponent, and for the remaining groups finitely many primes $p$ are needed, with one elementary $p$-group for each.
Section \ref{limit} proves the unitary test and the limit formula, and Section \ref{infinite} passes to infinite groups.

\subsection{Earlier results on the dependence on the group}
Hinrichs \cite[Theorem 1.1]{Hi} states that Fourier type $2$ with respect to $\R$ is equivalent to the corresponding inequality for trigonometric series on the circle, and to the inequalities for all cyclic groups $\Z/n\Z$ with a common constant.
He refers to \cite{PW} for a proof and attributes this theorem, too, mainly to Kwapie\'n.
Piotrowski \cite[Theorem 5.1]{Pio}, in joint work with Hinrichs \cite{HP}, proved $c_G(T)\le c_\T(T)$ for every locally compact abelian group $G$, where $\T$ is the circle group.
He names \cite{HiW} as a forerunner for the Cantor group.
Park \cite{Pa5} showed that for certain groups $G$ the operators of Fourier type $2$ with respect to $G$ and with respect to $\Z$ are the same.
In a later paper \cite{Pa} the same author obtained the inequality $c_G(T)\le c_\T(T)$, and equality when $G$ is not of bounded order (we refer to the published abstract).
Hinrichs and Lee \cite{HL} compared an operator on $G$ with its adjoint on $\dual G$ (we refer to the authors' manuscript).
Park \cite[Section 1]{Pa5} writes $\mathcal{FT}_p^G$ for the class of operators of Fourier type $p$ with respect to $G$, and says: ``the problem whether the operator ideal $\mathcal{FT}_p^G$ depends on $G$ or not is unsolved.''
For $p=2$ Theorem \ref{factor} answers this question: the class, with its norm, is the same for all infinite $G$.
For a finite group every bounded operator belongs to the class.
The earlier comparisons do not involve $\gamma_2(T)$.
The present proof does not use them.

\section{Copies and the joining step}\label{copies}

We record four facts about copies.
Let $J$ be a copy with labelled sets $E_j$ of size $m$ and phases $\omega$, and let $X$ be a Banach space.
We apply scalar matrices to vectors with entries in $X$ in the obvious way.

\emph{Isometry and contraction.}
For $x\in\ell^2_d(X)$ we have $\sum_{t}\norm{(Jx)(t)}^2=\sum_jm\cdot m^{-1}\norm{x_j}^2$, so $J$ is isometric.
For $y\in\ell^2(\Omega;X)$ the $j$-th entry of $J^*y$ is $m^{-1/2}\sum_{t\in E_j}\conj{\omega(t)}y(t)$.
Its squared norm is at most $\sum_{t\in E_j}\norm{y(t)}^2$, by the Cauchy--Schwarz inequality.
The sets are disjoint, so $J^*$ is a contraction.

\emph{Composition.}
If $A:\C^\Omega\to\C^{\Omega'}$ is a copy, whose labels are the points of $\Omega$, then $AJ$ is a copy.
Its $j$-th set is the union of the sets of $A$ with labels in $E_j$.
Coverages multiply.
The labelled sets of $AJ$ depend only on the labelled sets of $A$ and of $J$, not on the phases.

\emph{Change of phases.}
Let $K,K'$ be copies with the same labelled sets, and let $D$ be a diagonal unitary $d\times d$ matrix.
There is a diagonal unitary matrix $\Lambda$ on $\C^\Omega$ with
\begin{equation}\label{phases}
 \Lambda K=K'D .
\end{equation}
At a point with label $i$ let the entry of $\Lambda$ be the phase of $K'$ times $D_{ii}$ divided by the phase of $K$.
At the remaining points let it be $1$.

\begin{definition}
Let $\delta>0$ and let $U$ be a unitary $d\times d$ matrix.
A \emph{$\delta$-model} of $U$ on a finite abelian group $G$ is a pair of copies $J:\C^d\to\C^G$, $K:\C^d\to\C^{\dual G}$ with $\norm{F_GJ-KU}<\delta$.
\end{definition}

The next lemma is the reason for keeping the sets fixed.
The output sets of one model have to be the sets on which the next model expects its data.

\begin{lemma}\label{join}
Let $(J_U,K_U)$ and $(J_V,K_V)$ be $\delta$-models of $U$ and $V$ on $G$.
Assume that $K_U$ and $K_V$ have the same labelled sets.
For every diagonal unitary $d\times d$ matrix $D$ there is a diagonal unitary matrix $\Lambda$ on $\C^{\dual G}$ with
\[
 \norm{(F_G^*\Lambda F_G)J_U-J_V\,V^*DU}<2\delta .
\]
\end{lemma}
\begin{proof}
Choose $\Lambda$ with $\Lambda K_U=K_VD$ by \eqref{phases}.
Replace $F_GJ_U$ by $K_UU$.
This changes $F_G^*\Lambda F_GJ_U$ by less than $\delta$, and the result is $F_G^*\Lambda K_UU=F_G^*K_VDU$.
Moreover
\[
 F_G^*K_V-J_VV^*=F_G^*(K_VV-F_GJ_V)V^*
\]
has norm less than $\delta$.
Multiplication by $DU$ on the right gives the claim.
\end{proof}

\section{Prescribing phases by a multiplicative character}

For a finite abelian group $B$ the average of $\chi(u)$ over all characters $\chi$ of $B$ is $1$ for $u=1$ and $0$ for $u\ne1$.
We use this for the multiplicative group of a finite field.

\begin{lemma}\label{moment}
Let $k$ be a finite field, $S\subset k$ a nonempty set, and $0<\rho<1$.
There are a finite extension $\Fq$ of $k$ with $q>1/\rho$ and an element $s\in\Fq$ with $s+a\neq0$ for all $a\in S$ and the following property.
For all complex numbers $\omega_a$, $a\in S$, of modulus one there is a character $\chi$ of the multiplicative group $\Fq^\times$ with
\[
 \abs{\chi(s+a)-\omega_a}<\rho\qquad(a\in S).
\]
\end{lemma}
\begin{proof}
Choose an integer $b\ge1$ with
\begin{equation}\label{b}
 (1-\rho^2/4)^b<(2b+1)^{-|S|}.
\end{equation}
There are irreducible polynomials over $k$ of arbitrarily large degree, since there are infinitely many monic irreducible polynomials.
Take one of degree $\ell>b|S|$ with $|k|^\ell>1/\rho$.
Let $\Fq$ be the quotient of $k[Z]$ by it, and let $s$ be the residue class of $Z$.
No nonzero polynomial over $k$ of degree less than $\ell$ vanishes at $s$.
In particular $s+a\ne0$ for $a\in S$, since $\ell\ge2$.

Let $n_a$, $a\in S$, be integers with $\abs{n_a}\le b$, not all zero.
Then $\prod_a(s+a)^{n_a}\ne1$.
Otherwise the polynomials
\[
 \prod_{n_a>0}(Z+a)^{n_a}\quad\text{and}\quad\prod_{n_a<0}(Z+a)^{-n_a}
\]
agree at $Z=s$.
They are different by unique factorization, and their degrees are at most $b|S|<\ell$.
This is impossible.
Hence the average of $\prod_a\chi(s+a)^{n_a}$ over all characters $\chi$ of $\Fq^\times$ is zero.

Fix the numbers $\omega_a$, write $z_a=\chi(s+a)$, and average over $\chi$ the quantity
\[
 P(\chi)=\prod_{a\in S}\Bigl|\frac{1+\conj{\omega_a}z_a}2\Bigr|^{2b}
 =\prod_{a\in S}4^{-b}\bigl(1+\conj{\omega_a}z_a\bigr)^b\bigl(1+\omega_a\conj{z_a}\bigr)^b .
\]
It is a combination of the monomials $\prod_az_a^{n_a}$ with $\abs{n_a}\le b$.
Only the constant term survives, and the average is
\[
 \Bigl(4^{-b}\sum_{i=0}^b\tbinom bi^2\Bigr)^{|S|}=\Bigl(4^{-b}\tbinom{2b}b\Bigr)^{|S|}\ge(2b+1)^{-|S|},
\]
because $\binom{2b}b$ is the largest of the $2b+1$ binomial coefficients with sum $4^b$.
If $\abs{z_a-\omega_a}\ge\rho$ for some $a$, then the identity $\abs{1+\conj{\omega_a}z_a}^2=4-\abs{z_a-\omega_a}^2$ gives $P(\chi)\le(1-\rho^2/4)^b$.
By \eqref{b} this cannot happen for every $\chi$.
\end{proof}

The numbers $q$ and $s$ do not depend on the $\omega_a$.

\section{A multiplier inside a Fourier matrix}

An \emph{elementary $p$-group} is a group isomorphic to $\F_p^h$ with $h\ge1$.
A \emph{unitary multiplier} on a finite abelian group $G$ is a matrix $F_G^*\Lambda F_G$ with $\Lambda$ a diagonal unitary matrix on $\C^{\dual G}$.

\begin{lemma}\label{multiplier}
Let $G$ be an elementary $p$-group and $0<\delta<1$.
There are an elementary $p$-group $B$ and labelled sets in $B$ and in $\dual B$, with labels in $G$ and coverages greater than $1-\delta$, such that every unitary multiplier $M$ on $G$ has copies $A:\C^G\to\C^B$ and $C:\C^G\to\C^{\dual B}$ with these labelled sets and
\[
 \norm{F_BA-CM}<\delta .
\]
\end{lemma}
\begin{proof}
Write $n=|G|$ and $e_p(u)=\exp(2\pi iu/p)$ for $u\in\F_p$.
The characters of $G$ are the functions $u\mapsto e_p(a(u))$, where $a$ runs through the space $G'$ of linear forms $G\to\F_p$.
The functions
\[
 f_a(u)=n^{-1/2}e_p(a(u)),\qquad a\in G',
\]
form an orthonormal basis of $\C^G$, and $F_Gf_a$ is the coordinate vector at the character $a$.
So a unitary multiplier is a matrix with $Mf_a=\omega_af_a$, where $\abs{\omega_a}=1$.

\emph{The field.}
Choose a finite field $k$ of characteristic $p$ whose dimension over $\F_p$ is at least that of $G$, and an injective linear map $G'\to k$.
We write $a$ also for the image of $a$.
Apply Lemma \ref{moment} to the set $S\subset k$ of these images and $\rho=\delta$.
This gives $\Fq$ and $s$.
Choose a nonzero $\F_p$-linear map $\lambda:\Fq\to\F_p$ and put $\psi=e_p\circ\lambda$.
Since $G$ is the dual space of $G'$, there is a linear map $\pi:\Fq\to G$ with
\[
 a(\pi(z))=\lambda(az)\qquad(a\in G',\ z\in\Fq).
\]
It is surjective.
Otherwise some nonzero $a\in G'$ vanishes on its range, and then $\lambda(az)=0$ for all $z$, although $z\mapsto az$ is onto $\Fq$.
All fibres of $\pi$ have $q/n$ elements, and $f_a(\pi(z))=n^{-1/2}\psi(az)$.

\emph{The copies.}
Let $B=\Fq\times\Fq$.
Its characters are $(x,y)\mapsto\psi(\xi x+\eta y)$ with $(\xi,\eta)\in\Fq^2$, and these are distinct.
Put $m=q(q-1)/n$.
For a character $\chi$ of $\Fq^\times$ and $f\in\C^G$ define
\begin{align*}
 (A_\chi f)(x,y)&=m^{-1/2}\,\chi(y)\,\psi(sx/y)\,f(\pi(x/y)) &&(y\ne0),\\
 (C_\chi f)(\xi,\eta)&=m^{-1/2}\,\conj{\chi(\xi)}\,\psi(-s\eta/\xi)\,f(\pi(-\eta/\xi)) &&(\xi\ne0),
\end{align*}
and zero at the remaining points.
For fixed $y\neq0$ the quotient $x/y$ runs once through $\Fq$, so each label $u\in G$ occurs $(q-1)q/n=m$ times.
The same holds for $C_\chi$.
So $A_\chi$ and $C_\chi$ are copies.
Their coverages are $1-1/q>1-\delta$, and their labelled sets do not depend on $\chi$.

\emph{The transform.}
We have $(A_\chi f_a)(x,y)=(mn)^{-1/2}\chi(y)\psi((s+a)x/y)$ for $y\neq0$.
Therefore
\[
 (F_BA_\chi f_a)(\xi,\eta)=(mn)^{-1/2}\sum_{y\ne0}\chi(y)\,\psi(-\eta y)\;\frac1q\sum_{x\in\Fq}\psi\Bigl(\Bigl(\frac{s+a}y-\xi\Bigr)x\Bigr).
\]
The inner average is $1$ if $\xi y=s+a$, and $0$ otherwise.
Since $s+a\neq0$, there is no such $y$ for $\xi=0$.
For $\xi\ne0$ the only one is $y=(s+a)/\xi$, and the value is
\[
 (mn)^{-1/2}\,\chi(s+a)\,\conj{\chi(\xi)}\,\psi(-(s+a)\eta/\xi)=\chi(s+a)\,(C_\chi f_a)(\xi,\eta).
\]
Thus $F_BA_\chi f_a=\chi(s+a)\,C_\chi f_a$ for every $a\in G'$.

\emph{Conclusion.}
Given $M$ with $Mf_a=\omega_af_a$, choose $\chi$ by Lemma \ref{moment} with $\abs{\chi(s+a)-\omega_a}<\delta$ for all $a$.
Then $(F_BA_\chi-C_\chi M)f_a=(\chi(s+a)-\omega_a)C_\chi f_a$.
The vectors $C_\chi f_a$ are orthonormal, so the norm of $F_BA_\chi-C_\chi M$ is $\max_a\abs{\chi(s+a)-\omega_a}<\delta$.
\end{proof}

The shift by $s$ cannot be omitted.
For $s=0$ and $a=0$ the transform lives on $\xi=0$, which is disjoint from the intended output sets.

\section{Every unitary matrix on an elementary group}\label{elementary}

\begin{proposition}\label{elem}
Let $p$ be a prime, $d\ge1$ and $0<\tau<1$.
There are an elementary $p$-group $G$ and labelled sets $(E_j)_{j\le d}$ in $G$ and $(D_i)_{i\le d}$ in $\dual G$, with coverages greater than $1-\tau$, such that every unitary $d\times d$ matrix has a $\tau$-model on $G$ with these labelled sets.
\end{proposition}

Call a set $\mathcal U$ of unitary $d\times d$ matrices \emph{representable} if for every $\delta\in(0,1)$ there are an elementary $p$-group and labelled sets in it and in its dual, with coverages greater than $1-\delta$, such that every $U\in\mathcal U$ has a $\delta$-model with these labelled sets.

\begin{lemma}\label{step}
If $\mathcal U$ is representable, then so is the set of all $V^*DU$ with $U,V\in\mathcal U$ and $D$ diagonal unitary.
\end{lemma}
\begin{proof}
Let $0<\delta<1$.
Take a group $G$ and labelled sets for $\mathcal U$ with $\delta/3$ in place of $\delta$.
For this group $G$, take $B$ and labelled sets from Lemma \ref{multiplier}, again with $\delta/3$.
Given $U,V,D$, Lemma \ref{join} supplies a unitary multiplier $M$ on $G$ with $\norm{MJ_U-J_VV^*DU}<2\delta/3$.
Take copies $A,C$ for $M$.
Then
\[
 F_BAJ_U-CJ_V\,V^*DU=(F_BA-CM)J_U+C\,(MJ_U-J_VV^*DU)
\]
has norm less than $\delta$.
The labelled sets of $AJ_U$ and $CJ_V$ are the same for all $U,V,D$, and their coverages exceed $(1-\delta/3)^2>1-\delta$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{elem} when $d$ is a power of $p$]
Let $d=p^r$ with $r\ge1$ and $H=\F_p^r$.
Fix enumerations of $H$ and of $\dual H$.
Then $F_H$ is a unitary $d\times d$ matrix, and the set $\mathcal U_0=\{F_H\}$ is representable: use $G=H$, sets of one point and all phases equal to $1$.
Let $\mathcal U_{j+1}$ be the set of all $V^*DU$ with $U,V\in\mathcal U_j$ and $D$ diagonal unitary.
By Lemma \ref{step} each $\mathcal U_j$ is representable.

\emph{The union is a group.}
The set $\mathcal U_1$ consists of all unitary multipliers on $H$ and contains the identity matrix $I$.
If $I\in\mathcal U_j$, then $U=I^*IU\in\mathcal U_{j+1}$ for $U\in\mathcal U_j$.
So $\mathcal U_1\subset\mathcal U_2\subset\cdots$.
If $U,V\in\mathcal U_j$ with $j\ge1$, then $V^*=V^*II\in\mathcal U_{j+1}$, and $VU=(V^*)^*IU\in\mathcal U_{j+2}$.
Diagonal unitary matrices $I^*DI$ belong to $\mathcal U_2$.
Hence $\Gamma=\bigcup_{j\ge1}\mathcal U_j$ is a group that contains all diagonal unitary matrices.

\emph{The union is dense.}
Let $\mathfrak g$ be the set of all Hermitian $d\times d$ matrices $Q$ such that $\exp(itQ)$ lies in the closure $\conj\Gamma$ for all real $t$.
It is closed under real multiples.
It is closed under sums, because
\[
 \exp(it(Q+Q'))=\lim_{r\to\infty}\bigl(\exp(itQ/r)\exp(itQ'/r)\bigr)^r .
\]
Indeed the $r$-th power on the right and $\exp(it(Q+Q')/r)^r$ are powers of unitary matrices that differ by $O(r^{-2})$, by the exponential series.
A telescoping sum of $r$ terms bounds the difference of the powers by $O(r^{-1})$.
Every real diagonal matrix belongs to $\mathfrak g$.
The projection $P$ onto the constant functions on $H$ is $F_H^*\Lambda_0F_H$, where $\Lambda_0$ is the diagonal projection onto the coordinate of the trivial character.
So $\exp(itP)$ is a unitary multiplier, and $P\in\mathfrak g$.
Conjugation by the diagonal unitary matrix with diagonal $z=(z_1,\dots,z_d)$ gives $zz^*/d\in\mathfrak g$ for all $z$ with $\abs{z_j}=1$.

These matrices span the real space of Hermitian matrices.
To see this, let $Q$ be Hermitian and orthogonal to all of them for the inner product $\tr(QQ')$.
Orthogonality to the real diagonal matrices gives $Q_{jj}=0$.
Then $\sum_{j\ne l}Q_{jl}\conj{z_j}z_l=z^*Qz=0$ for all $z$ in the product of circles.
The functions $\conj{z_j}z_l$ with $j\neq l$ are distinct nonconstant monomials, so all $Q_{jl}$ vanish.
Thus $\mathfrak g$ contains every Hermitian matrix.
A unitary matrix $U$ can be written as $S\diag(e^{i\theta_1},\dots,e^{i\theta_d})S^*$ with $S$ unitary and $\theta_j$ real.
So $U=\exp(iQ)$ with $Q=S\diag(\theta_1,\dots,\theta_d)S^*$ Hermitian, and $U\in\conj\Gamma$.

\emph{One stage suffices for the error $\tau$.}
The unitary group is compact, so finitely many open balls of radius $\tau/3$ with centres in $\Gamma$ cover it.
The centres lie in one set $\mathcal U_j$.
Take the group and the labelled sets for $\mathcal U_j$ and $\delta=\tau/3$.
Given a unitary matrix $U$, let $U_0$ be a centre with $\norm{U-U_0}<\tau/3$ and let $(J,K)$ be its model.
Then $\norm{F_GJ-KU}\le\norm{F_GJ-KU_0}+\norm{K(U_0-U)}<\tau$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{elem} in general]
Choose a power $d'=p^r$, $r\ge1$, so large that $l=\lfloor d'/d\rfloor\ge1$ and $ld/d'>1-\tau/3$.
Let $R:\C^d\to\C^{d'}$ be the copy that repeats a vector in $l$ consecutive blocks,
\[
 Rv=l^{-1/2}(v,\dots,v,0,\dots,0).
\]
For a unitary $d\times d$ matrix $U$ let $U'$ be the block diagonal $d'\times d'$ matrix with $l$ blocks $U$ and an identity block.
Then $U'R=RU$.
Apply the first case to $d'$ and $\tau/3$, and let $(J,K)$ be the model of $U'$.
Then
\[
 F_GJR-KRU=(F_GJ-KU')R
\]
has norm less than $\tau/3$.
The labelled sets of $JR$ and $KR$ do not depend on $U$, and their coverages exceed $(1-\tau/3)^2>1-\tau$.
\end{proof}

\section{Transfer to every large finite abelian group}\label{transfer}

Let $H$ and $G$ be finite abelian groups.
A \emph{transfer} from $H$ to $G$ with error $\eta$ is a pair of copies $A:\C^H\to\C^G$ and $C:\C^{\dual H}\to\C^{\dual G}$ with $\norm{F_GA-CF_H}\le\eta$.
It carries models from $H$ to $G$.
If $(J,K)$ is a $\delta$-model of $U$ on $H$, then
\begin{equation}\label{carry}
 F_G(AJ)-(CK)U=(F_GA-CF_H)J+C(F_HJ-KU),
\end{equation}
so $(AJ,CK)$ is an $(\eta+\delta)$-model of $U$ on $G$.
Its labelled sets do not depend on $U$ if those of $J$ and $K$ do not, and the coverages multiply.
We construct transfers from an elementary group to large cyclic groups, to products, and to groups with many equal cyclic factors.

\subsection{Large cyclic groups}
Write $e(t)=\exp(2\pi it)$, and use Lebesgue measure on the torus $\T^h=\R^h/\Z^h$.

\begin{proposition}\label{cyclic}
Let $H$ be an elementary $p$-group.
For every $\eta>0$ there is $M$ such that for every $N\ge M$ there is a transfer from $H$ to $\Z/N\Z$ with error at most $\eta$ and with both coverages at least $1-\eta$.
\end{proposition}

The input copy should be a function that is almost constant in modulus on each of $|H|$ disjoint cells.
The output copy should have Fourier coefficients of equal modulus.
A quadratic phase does both.

\begin{lemma}\label{chirp}
Let $b$ run through the positive multiples of $p$ and put
\[
 g_b(x)=b^{-1/2}\sum_{k=0}^{b-1}e\Bigl(kx-\frac{k^2}{2bp}\Bigr)\qquad(x\in\T).
\]
There are measurable functions $v_b$ on $\T$ with $\abs{v_b}=\sqrt p$ on $[0,1/p)$ and $v_b=0$ elsewhere, such that $\norm{g_b-v_b}_{L^2(\T)}\to0$ as $b\to\infty$.
\end{lemma}
\begin{proof}
Let $w=p\,\mathbf 1_{[0,1/p)}$.
We show that $\abs{g_b}^2\to w$ in $L^2(\T)$ by comparing Fourier coefficients.
For an integer $r$ with $0\le r<b$ the coefficient of $\abs{g_b}^2$ at $r$ is
\[
 \frac1b\sum_{k=0}^{b-1-r}e\Bigl(-\frac{(k+r)^2-k^2}{2bp}\Bigr)=\frac1b\,e\Bigl(-\frac{r^2}{2bp}\Bigr)\sum_{k=0}^{b-1-r}e\Bigl(-\frac{kr}{bp}\Bigr).
\]
For fixed $r$ it converges to $\int_0^1e(-rt/p)\,dt$, which is the $r$-th coefficient of $w$.
For $0<r<b$ the geometric sum and the inequality $\sin u\ge2u/\pi$ on $[0,\pi/2]$ bound its modulus by
\[
 \frac1{b\sin(\pi r/(bp))}\le\frac p{2r},
\]
since $r/(bp)\le1/2$.
For $r\ge b$ the coefficient is zero.
The limits satisfy the same bound.
Negative $r$ follow by conjugation.
The bound is square summable, so Parseval's identity and dominated convergence give $\norm{\abs{g_b}^2-w}_{L^2}\to0$.

Let $v_b$ have modulus $\sqrt w$ and the phase of $g_b$, with phase $1$ where $g_b=0$.
Since $(u-u')^2\le\abs{u^2-u'^2}$ for $u,u'\ge0$, we obtain
\[
 \norm{g_b-v_b}_{L^2}^2=\int_\T\bigl(\abs{g_b}-\sqrt w\bigr)^2\le\norm{\abs{g_b}^2-w}_{L^1}\le\norm{\abs{g_b}^2-w}_{L^2}\to0.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition \ref{cyclic}]
Let $H=\F_p^h$ and $n=p^h$.
Identify $H$ and $\dual H$ with $\{0,\dots,p-1\}^h$, so that $F_H$ has the entries $n^{-1/2}e(-i\cdot j/p)$ with $i\in\dual H$ and $j\in H$.
For $j\in H$ define functions on $\T^h$ by
\[
 (\Phi e_j)(z)=\prod_{i=1}^hg_b\Bigl(z_i-\frac{j_i}p\Bigr),\qquad(\Psi e_j)(z)=\prod_{i=1}^hv_b\Bigl(z_i-\frac{j_i}p\Bigr),
\]
where $e_j$ is the $j$-th coordinate vector of $\C^H$.
Extend $\Phi$ and $\Psi$ linearly to $\C^H$.

The function $\Psi e_j$ has modulus $p^{h/2}=\sqrt n$ on the cell $\prod_i[j_i/p,(j_i+1)/p)$ and vanishes elsewhere.
The $n$ cells are disjoint.
Every factor $g_b$ or $v_b$ has $L^2$ norm one, so replacing the factors one at a time gives
\begin{equation}\label{col}
 \norm{(\Phi-\Psi)e_j}_{L^2(\T^h)}\le h\,\norm{g_b-v_b}_{L^2(\T)} .
\end{equation}
For $f\in\C^H$, the function $\Phi f$ is a trigonometric polynomial with frequencies in the cube $\{0,\dots,b-1\}^h$, and its coefficient at $k$ is
\begin{equation}\label{coef}
 (p/b)^{h/2}\,e\Bigl(-\frac{\abs k^2}{2bp}\Bigr)\,(F_Hf)(k\bmod p),\qquad \abs k^2=\sum_ik_i^2 .
\end{equation}

\emph{Sampling.}
Given $N\ge p^h$, let $b$ be the largest multiple of $p$ with $b^h\le N$.
Then $N<(b+p)^h$, so $b\to\infty$ and $b^h/N\to1$ as $N\to\infty$.
Put $\beta=(1,b,\dots,b^{h-1})$.
For $\theta\in\T^h$ and a function $g$ on $\T^h$ define a function on $\Z/N\Z$ by
\[
 (\Sigma_\theta g)(t)=N^{-1/2}\,g(\theta+t\beta/N).
\]
By translation invariance the average of $\norm{\Sigma_\theta g}^2$ over $\theta$ is $\norm g_{L^2(\T^h)}^2$.
By \eqref{col} there is $\theta$ with
\[
 \sum_{j\in H}\norm{\Sigma_\theta(\Phi-\Psi)e_j}^2\le\delta^2,\qquad\delta:=\sqrt n\,h\,\norm{g_b-v_b}_{L^2(\T)} .
\]
Fix this $\theta$ and write $\Sigma=\Sigma_\theta$.
By the Cauchy--Schwarz inequality, $\norm{\Sigma\Phi-\Sigma\Psi}\le\delta$ as an operator on $\C^H$.
By Lemma \ref{chirp}, $\delta\to0$ as $N\to\infty$.

\emph{The output copy.}
Let $k$ run through $\{0,\dots,b-1\}^h$.
By base $b$ expansion, the integers $k\cdot\beta$ run once through $0,1,\dots,b^h-1$, and $b^h\le N$.
So the function $\Sigma\Phi f$ on $\Z/N\Z$ has Fourier transform $F_{\Z/N\Z}\Sigma\Phi f$ equal to $e(k\cdot\theta)$ times the number \eqref{coef} at the frequency $k\cdot\beta$, and zero at all other frequencies.
Each residue class $k\bmod p$ occurs $(b/p)^h$ times.
Hence $F_{\Z/N\Z}\Sigma\Phi=CF_H$, where $C$ is a copy with coverage $b^h/N$.
In particular $\Sigma\Phi$ is an isometry.

\emph{The input copy.}
Let $t_j$ be the number of $t\in\Z/N\Z$ for which $\theta+t\beta/N$ lies in the $j$-th cell.
At these points $\Sigma\Psi e_j$ has modulus $\sqrt{n/N}$, and it vanishes elsewhere.
So $\norm{\Sigma\Psi e_j}^2=nt_j/N$.
Since $\Sigma\Phi e_j$ has norm one,
\[
 \bigl|\sqrt{nt_j/N}-1\bigr|\le\delta\qquad(j\in H).
\]
Assume $\delta<1$ and let $m=\min_jt_j>0$.
For each $j$ keep $m$ of the $t_j$ points.
There replace the modulus $\sqrt{n/N}$ by $m^{-1/2}$ without a change of phase, and put zero at the other points.
This turns $\Sigma\Psi$ into a copy $A$.
Its coverage is $nm/N\ge(1-\delta)^2$.
The squared change in the $j$-th column is
\[
 \frac{(t_j-m)n}N+\Bigl(1-\sqrt{\frac{nm}N}\Bigr)^2\le(1+\delta)^2-(1-\delta)^2+\delta^2=4\delta+\delta^2 .
\]
The changes in different columns have disjoint supports, so $\norm{A-\Sigma\Psi}\le\sqrt{4\delta+\delta^2}$.
Altogether
\[
 \norm{F_{\Z/N\Z}A-CF_H}=\norm{A-\Sigma\Phi}\le\sqrt{4\delta+\delta^2}+\delta\to0 .\qedhere
\]
\end{proof}

\subsection{Flat functions and products}

\begin{lemma}\label{flat}
On every finite abelian group $R$ there is a function $\nu$ with $\abs\nu=1$ on $R$ and $\abs{F_R\nu}=1$ on $\dual R$.
\end{lemma}
\begin{proof}
If $\nu_1,\nu_2$ have this property on $R_1,R_2$, then $\nu_1\otimes\nu_2$ has it on $R_1\times R_2$.
So let $R=\Z/r\Z$.
Put $c=0$ for even $r$ and $c=1$ for odd $r$, and let $\nu(t)=e((t^2+ct)/(2r))$.
Replacing $t$ by $t+r$ adds the integer $t+(r+c)/2$ to the exponent, so $\nu$ is well defined on $R$.
For $s\in R$,
\[
 \sum_{t\in R}\nu(t+s)\conj{\nu(t)}=\nu(s)\sum_{t\in R}e(st/r),
\]
which is $r$ for $s=0$ and zero otherwise.
Hence
\[
 \abs{(F_R\nu)(\xi)}^2=\frac1r\sum_{s\in R}\conj{\xi(s)}\sum_{t\in R}\nu(t+s)\conj{\nu(t)}=1 .\qedhere
\]
\end{proof}

\begin{lemma}\label{product}
If there is a transfer from $H$ to $G$ with error $\eta$, then for every finite abelian group $R$ there is a transfer from $H$ to $G\times R$ with the same error and the same coverages.
\end{lemma}
\begin{proof}
Let $(A,C)$ be the transfer to $G$ and let $\nu$ be as in Lemma \ref{flat}.
Put $\nu_0=|R|^{-1/2}\nu$.
Then $\nu_0$ and $F_R\nu_0$ have constant modulus $|R|^{-1/2}$.
So $A'f=Af\otimes\nu_0$ and $C'f=Cf\otimes F_R\nu_0$ define copies.
Their labelled sets are the products of the old ones with $R$ and with $\dual R$, so the coverages do not change.
Since $F_{G\times R}=F_G\otimes F_R$ and $F_R\nu_0$ is a unit vector, the error does not change.
\end{proof}

\subsection{A subgroup that does not split}

If $H$ is a direct factor of $G$, then Lemma \ref{product} gives an exact transfer from $H$ to $G$.
The group $\Z/4\Z$ contains the elementary group $\{0,2\}$, but not as a direct factor.
In such a case we use the group and its dual together.

\begin{lemma}\label{lift}
Let $H$ be a subgroup of a finite abelian group $L$.
There is a transfer from $H$ to $L\times\dual L$ with error zero and both coverages equal to one.
\end{lemma}
\begin{proof}
Write $n=|H|$, $\mu=|L/H|$ and $m=\mu|L|$.
Choose a representative $r_c\in L$ for each coset $c\in L/H$.
Take $\nu$ on the group $\dual H$ from Lemma \ref{flat}.
Then $F_{\dual H}\nu$ is a function of modulus one on $H$.
Define
\[
 (Af)(r_c+u,\alpha)=m^{-1/2}\,\alpha(r_c)\,\nu(\alpha|_H)\,f(u)\qquad(c\in L/H,\ u\in H,\ \alpha\in\dual L).
\]
Each label $u\in H$ occurs at $\mu|L|=m$ points, and all $|L|^2=nm$ points are used.
So $A$ is a copy with coverage one.

The dual of $L\times\dual L$ is $\dual L\times L$, where $(\xi,s)$ is the character $(x,\alpha)\mapsto\xi(x)\alpha(s)$.
In the Fourier transform of $Af$ at $(\xi,s)$ the sum over $u$ gives $\sqrt n\,(F_Hf)(\xi|_H)$.
Hence
\begin{equation}\label{lifted}
 (F_{L\times\dual L}Af)(\xi,s)=\frac{\sqrt n}{|L|\sqrt m}\,(F_Hf)(\xi|_H)\sum_{c\in L/H}\conj{\xi(r_c)}\sum_{\alpha\in\dual L}\nu(\alpha|_H)\,\alpha(r_c-s).
\end{equation}
Every character of $H$ has exactly $\mu$ extensions to $L$, and they form a coset of the group of characters that are trivial on $H$.
So the sum of $\alpha(r_c-s)$ over the extensions $\alpha$ of a given $\beta\in\dual H$ is zero if $r_c-s\notin H$, and $\mu\beta(r_c-s)$ if $r_c-s\in H$.
Only the coset $c$ of $s$ contributes to \eqref{lifted}, and for it the sum over $\alpha$ is
\[
 \mu\sum_{\beta\in\dual H}\nu(\beta)\,\conj{\beta(s-r_c)}=\mu\sqrt n\,(F_{\dual H}\nu)(s-r_c).
\]
Since $\mu n=|L|$, we obtain
\[
 (F_{L\times\dual L}Af)(\xi,s)=m^{-1/2}\,\conj{\xi(r_c)}\,(F_{\dual H}\nu)(s-r_c)\,(F_Hf)(\xi|_H),\qquad c=s+H .
\]
The factors $\conj{\xi(r_c)}$ and $(F_{\dual H}\nu)(s-r_c)$ have modulus one.
Each label $\xi|_H\in\dual H$ occurs $\mu|L|=m$ times.
So the right side is $C(F_Hf)$ for a copy $C$ of coverage one.
\end{proof}

\subsection{Proof of Theorem \ref{main}}
We may assume $\eps<1$.
All choices below are made before the unitary matrix $U$ is given.

First take $p=2$.
Let $H_2$ be the elementary $2$-group, with its labelled sets, from Proposition \ref{elem} for $d$ and $\tau=\eps/3$.
By Proposition \ref{cyclic} there is $M\ge2$ such that for all $N\ge M$ there is a transfer from $H_2$ to $\Z/N\Z$ with error at most $\eps/3$ and coverages at least $1-\eps/3$.
Next, for each prime $p<M$, let $\F_p^{h_p}$ be the group from Proposition \ref{elem} for $d$ and $\tau=\eps/3$.
Put
\[
 N_0=1+\prod_{\substack{p\text{ prime},\ a\ge1\\p^a<M}}(p^a)^{2h_p-1}.
\]
Let $G$ be a finite abelian group with $|G|\ge N_0$, and let $N$ be its exponent, that is, the largest order of an element.

\emph{Case $N\ge M$.}
A cyclic subgroup of order $N$ is a direct factor, so $G\cong\Z/N\Z\times R$.
Lemma \ref{product} gives a transfer from $H_2$ to $G$ with error at most $\eps/3$ and coverages at least $1-\eps/3$.
By \eqref{carry} every $U$ has a model on $G$ with error less than $2\eps/3$, with fixed labelled sets of coverage at least $(1-\eps/3)^2>1-\eps$.

\emph{Case $N<M$.}
Write $G$ as a product of cyclic groups of prime power order.
The orders $p^a$ that occur are less than $M$.
Since $|G|\ge N_0$, some $\Z/p^a\Z$ occurs at least $2h_p$ times.
Let $L=(\Z/p^a\Z)^{h_p}$.
Since $L\cong\dual L$, we have $G\cong L\times\dual L\times R$ for some $R$.
The group $L$ contains $p^{a-1}L\cong\F_p^{h_p}$.
Lemmas \ref{lift} and \ref{product} give a transfer from $\F_p^{h_p}$ to $G$ with error zero and coverages one.
By \eqref{carry} every $U$ has a model on $G$ with error less than $\eps/3$, with fixed labelled sets of coverage greater than $1-\eps/3$.\qed

\section{The unitary test and the limit over finite groups}\label{limit}

Let $T:X\to Y$ be a bounded operator between complex Banach spaces.
For a scalar matrix $W=(W_{ij})$ with $a$ rows and $d$ columns let $\kappa(W,T)$ be the norm of the operator
\[
 \ell^2_d(X)\to\ell^2_a(Y),\qquad(x_j)\mapsto\Bigl(\sum_jW_{ij}Tx_j\Bigr)_i .
\]
By Section \ref{copies}, for copies $J$ and $K$ of the appropriate sizes,
\begin{equation}\label{compress}
 \kappa(K^*WJ,T)\le\kappa(W,T).
\end{equation}
By the Cauchy--Schwarz inequality in each row, a $d\times d$ matrix $W$ satisfies
\begin{equation}\label{hs}
 \kappa(W,T)\le\Bigl(\sum_{i,j}\abs{W_{ij}}^2\Bigr)^{1/2}\norm T\le\sqrt d\,\norm W\,\norm T .
\end{equation}
For a finite abelian group $L$ use the counting measure on $L$.
The dual Haar measure on $\dual L$ is the counting measure divided by $|L|$, and so
\begin{equation}\label{finite}
 c_L(T)=\kappa(F_L,T).
\end{equation}

\begin{proposition}\label{test}
We have $\gamma_2(T)=\sup_U\kappa(U,T)$, where $U$ runs through the unitary matrices of all sizes.
If this number is finite, then $T=BA$ for some $A:X\to H$ and $B:H\to Y$ with $H$ a Hilbert space and $\norm A\norm B=\gamma_2(T)$.
\end{proposition}
\begin{proof}
Let $\sigma=\sup_U\kappa(U,T)$.
If $T=BA$ through $H$, then for $U$ unitary
\[
 \sum_i\bignorm{\sum_jU_{ij}Tx_j}^2\le\norm B^2\sum_i\bignorm{\sum_jU_{ij}Ax_j}^2=\norm B^2\sum_j\norm{Ax_j}^2\le\norm B^2\norm A^2\sum_j\norm{x_j}^2 .
\]
Hence $\sigma\le\gamma_2(T)$, and we may assume $\sigma<\infty$.

\emph{Lists with equal moments.}
Let $X^*$ be the complex dual space of $X$, and for $x\in X$ put
\[
 R_x:X^*\to\R,\qquad R_x(\varphi)=\abs{\varphi(x)}^2 .
\]
Let $(x_j)$ and $(y_i)$ be finite lists in $X$ with $\sum_jR_{x_j}=\sum_iR_{y_i}$.
We claim that
\begin{equation}\label{moments}
 \sum_i\norm{Ty_i}^2\le\sigma^2\sum_j\norm{x_j}^2 .
\end{equation}
Add zeros so that both lists have the same length $d$.
The vectors $(\varphi(x_j))_j$ and $(\varphi(y_i))_i$ in $\C^d$ have equal norms for every $\varphi\in X^*$.
Both depend linearly on $\varphi$.
So the first vector determines the second, and the map from the first to the second is a linear isometry between subspaces of $\C^d$.
Extend it to a unitary matrix $U$.
Then $\varphi(y_i)=\varphi(\sum_jU_{ij}x_j)$ for all $\varphi$, and so $y_i=\sum_jU_{ij}x_j$, because $X^*$ separates the points of $X$.
Now \eqref{moments} is the inequality $\kappa(U,T)\le\sigma$.

\emph{A dominated functional.}
Let $\mathcal Q$ be the real linear span of the functions $R_x$.
For $g\in\mathcal Q$ define
\[
 P(g)=\inf\Bigl\{\sigma^2\sum_j\norm{x_j}^2-\sum_i\norm{Ty_i}^2:\ g=\sum_jR_{x_j}-\sum_iR_{y_i}\Bigr\},
\]
where the infimum is over finite lists.
Such representations of $g$ exist, since $cR_x=R_{\sqrt cx}$ for $c\ge0$.
Call the number in braces the cost of the representation.
By \eqref{moments} every representation of $g=0$ has nonnegative cost.
Joining a representation of $g$ with a fixed representation of $-g$ gives a representation of $0$, and the costs add.
So the costs for $g$ are bounded below, and $P(g)$ is finite.
Joining and rescaling lists show that $P(g+g')\le P(g)+P(g')$ and $P(cg)=cP(g)$ for $c>0$.
Also $P(0)=0$.

By the Hahn--Banach theorem, applied to the zero functional on the subspace $\{0\}$, there is a real linear functional $\ell$ on $\mathcal Q$ with $\ell\le P$.
The one-term representations of $R_x$ and $-R_x$ give $\ell(R_x)\le\sigma^2\norm x^2$ and $-\ell(R_x)\le-\norm{Tx}^2$.
Thus
\begin{equation}\label{sandwich}
 \norm{Tx}^2\le\ell(R_x)\le\sigma^2\norm x^2\qquad(x\in X).
\end{equation}

\emph{The Hilbert space.}
Extend $\ell$ to a complex linear functional on $\mathcal Q+i\mathcal Q$.
For $x,y\in X$ the function $\varphi\mapsto\varphi(x)\conj{\varphi(y)}$ belongs to this space, since
\[
 \varphi(x)\conj{\varphi(y)}=\frac14\sum_{r=0}^3i^rR_{x+i^ry}(\varphi).
\]
Let $\ip xy$ be the value of $\ell$ at it.
This is a Hermitian form, linear in $x$, with $\ip xx=\ell(R_x)\ge0$.
Divide $X$ by the null space of the form, and let $H$ be the completion.
Let $A:X\to H$ be the quotient map.
By \eqref{sandwich}, $\norm A\le\sigma$ and $\norm{Tx}\le\norm{Ax}$.
So $B(Ax)=Tx$ is well defined on the dense subspace $A(X)$ and extends to an operator $B:H\to Y$ with $\norm B\le1$.
Then $T=BA$ and $\norm A\norm B\le\sigma\le\gamma_2(T)$, so equality holds throughout.
\end{proof}

\begin{proposition}\label{finitelimit}
As $|L|\to\infty$ through all finite abelian groups, $c_L(T)\to\gamma_2(T)$.
Moreover $c_L(T)\le\gamma_2(T)$ for every $L$.
\end{proposition}
\begin{proof}
The upper bound follows from \eqref{finite} and Proposition \ref{test}.
Fix a unitary $d\times d$ matrix $U$ and $\eps>0$.
Let $|L|\ge N_0$, with $N_0$ from Theorem \ref{main}, and let $J,K$ be the copies for $U$ on $L$.
Since $K^*K=I$, we have $\norm{K^*F_LJ-U}=\norm{K^*(F_LJ-KU)}<\eps$.
By \eqref{compress}, \eqref{hs} and \eqref{finite},
\[
 \kappa(U,T)\le\kappa(K^*F_LJ,T)+\sqrt d\,\eps\norm T\le c_L(T)+\sqrt d\,\eps\norm T .
\]
Hence $\kappa(U,T)\le\liminf_{|L|\to\infty}c_L(T)+\sqrt d\,\eps\norm T$.
Let $\eps\to0$ for fixed $U$, and then take the supremum over $U$.
By Proposition \ref{test}, $\gamma_2(T)\le\liminf c_L(T)$, also when $\gamma_2(T)=\infty$.
\end{proof}

The order of the limits matters.
The error $\sqrt d\,\eps\norm T$ involves the size $d$ of the fixed matrix $U$ and not the order of $L$.

\section{Infinite groups}\label{infinite}

Let $G$ be an infinite locally compact abelian group, with the group operation written as addition.
Two remarks on \eqref{type} hold for all $X$ and $Y$.
Each side is the $L^2$ norm of a function with values in a finite-dimensional space, so no question of measurability arises.
The left side depends only on the function $\sum_jf_jx_j$ and not on its representation: write the $x_j$ in a basis of their span.

\emph{Upper bound.}
Let $T=BA$ through a Hilbert space $H$.
Expand the vectors $Ax_j$ in an orthonormal basis of their span.
Plancherel's theorem for scalar functions gives $\norm{\sum_j\dual{f_j}Ax_j}_{L^2(\dual G;H)}=\norm{\sum_jf_jAx_j}_{L^2(G;H)}$.
Hence $c_G(T)\le\norm B\norm A$, and so $c_G(T)\le\gamma_2(T)$.

For the lower bound we recover the tests on finite groups from finitely many translates of one function.
Write $\tau_sg(t)=g(t-s)$ for $s\in G$.
The Fourier transform of $\tau_sg$ is $\conj{\xi(s)}\,\dual g(\xi)$.
Given finitely many distinct points $s\in G$, there is an open neighbourhood $V$ of $0$ with compact closure for which the sets $s+V$ are disjoint: choose $V$ so small that $V-V$ contains no difference of two of the points.
Let $h=\mathbf 1_V/\abs V^{1/2}$, where $\abs V$ is the Haar measure of $V$.
Then $h$ is a unit vector in $L^2(G)$, and the functions $\tau_sh$ have disjoint supports.

\begin{lemma}\label{subgroup}
If $L$ is a finite subgroup of $G$, then $c_G(T)\ge c_L(T)$.
\end{lemma}
\begin{proof}
Choose $h$ as above for the points of $L$.
Let $x_s\in X$ for $s\in L$, and put $f=\sum_{s\in L}(\tau_sh)\,x_s$.
Then $\norm f^2=\sum_s\norm{x_s}^2$, because the supports are disjoint.
Put
\[
 W(\beta)=\bignorm{\sum_{s\in L}\conj{\beta(s)}\,Tx_s}^2\qquad(\beta\in\dual L).
\]
The squared norm on the left side of \eqref{type} is
\[
 \int_{\dual G}\abs{\dual h(\xi)}^2\,W(\xi|_L)\,d\xi .
\]
By Plancherel's theorem $\int\abs{\dual h(\xi)}^2\,\xi(s)\,d\xi=\ip h{\tau_sh}$, which is $1$ for $s=0$ and $0$ for the other $s\in L$.
Every function $W$ on $\dual L$ is a linear combination of the functions $\beta\mapsto\beta(s)$, $s\in L$.
So the integral equals the average $|L|^{-1}\sum_{\beta\in\dual L}W(\beta)$.
This is the squared norm of $(F_L\otimes T)(x_s)$ in $\ell^2(\dual L;Y)$.
Now use \eqref{finite}.
\end{proof}

\begin{lemma}\label{infiniteorder}
If $G$ contains an element $a$ of infinite order, then $c_G(T)\ge c_{\Z/N\Z}(T)$ for every $N\ge1$.
\end{lemma}

The subgroup generated by $a$ may be dense in $G$, as for an irrational rotation of the circle.
We therefore work with finitely many translates at a time.

\begin{proof}
Fix $N$ and let $r\ge1$.
Choose $h$ as above for the points $ja$, $0\le j<Nr$, and put
\[
 g=r^{-1/2}\sum_{l=0}^{r-1}\tau_{lNa}h .
\]
The functions $g,\tau_ag,\dots,\tau_{(N-1)a}g$ have norm one and disjoint supports.
In $\tau_{Na}g-g$ all but the two end terms cancel, so
\begin{equation}\label{almost}
 \norm{\tau_{Na}g-g}\le2/\sqrt r .
\end{equation}
Let $z(\xi)=\conj{\xi(a)}$.
Then $\tau_{ja}g$ has the Fourier transform $z(\xi)^j\dual g(\xi)$.
For a continuous function $W$ on the unit circle put $\Lambda(W)=\int_{\dual G}\abs{\dual g(\xi)}^2\,W(z(\xi))\,d\xi$.
This is a positive linear functional.
By Plancherel's theorem and \eqref{almost},
\begin{equation}\label{lambda}
 \Lambda(1)=1,\qquad\Lambda(z^j)=\ip{\tau_{ja}g}g=0\quad(1\le j<N),\qquad\Lambda\bigl(\abs{z^N-1}^2\bigr)\le4/r .
\end{equation}

We claim that for fixed $W$ and $r\to\infty$, $\Lambda(W)$ converges to the average of $W$ over the $N$-th roots of unity.
Let $P$ be the polynomial of degree less than $N$ that agrees with $W$ at these roots.
By \eqref{lambda}, $\Lambda(P)=P(0)$.
This is also the average of $P$, and hence of $W$, over the roots.
Let $\eta>0$.
The set where $\abs{W-P}\ge\eta$ is compact and contains no $N$-th root of unity.
So there is a constant $C_\eta$ with $\abs{W-P}\le\eta+C_\eta\abs{z^N-1}^2$ on the whole circle.
By \eqref{lambda}, $\abs{\Lambda(W)-P(0)}\le\eta+4C_\eta/r$.
Let $r\to\infty$ and then $\eta\to0$.
This proves the claim.

Now let $x_0,\dots,x_{N-1}\in X$ and $f=\sum_{j=0}^{N-1}(\tau_{ja}g)\,x_j$.
Then $\norm f^2=\sum_j\norm{x_j}^2$, and the squared norm on the left side of \eqref{type} is $\Lambda(W)$ for
\[
 W(z)=\bignorm{\sum_{j=0}^{N-1}z^j\,Tx_j}^2 .
\]
By the claim it converges to $N^{-1}\sum_{z^N=1}W(z)$, the squared norm of $(F_{\Z/N\Z}\otimes T)(x_j)$.
Now use \eqref{finite}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{factor}]
Attainment is part of Proposition \ref{test}, and the limit over finite groups is Proposition \ref{finitelimit}.
The upper bound $c_G(T)\le\gamma_2(T)$ was shown above.
For the lower bound there are two cases.

If $G$ contains an element of infinite order, then Lemma \ref{infiniteorder} gives $c_G(T)\ge c_{\Z/N\Z}(T)$ for all $N$.
By Proposition \ref{finitelimit} the right side tends to $\gamma_2(T)$.

If every element of $G$ has finite order, then every finite subset generates a finite subgroup.
Since $G$ is infinite, it contains finite subgroups $L$ of arbitrarily large order.
Lemma \ref{subgroup} gives $c_G(T)\ge c_L(T)$, and again the right side tends to $\gamma_2(T)$.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from artificial intelligence, including Beyond, a research system operated by Nth Research Collective.
The statements of the theorems and the main constructions come from an earlier draft that was written by artificial intelligence.
Beyond assisted with the literature search, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.
No step of a proof depends on a computer calculation.
The source files are available at \url{https://github.com/Nth-Research-Collective/research/tree/main/projects/fourier-models}.

\end{document}